\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=27mm,vmargin=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153D47}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={Stable weighted basis counting and exponential formulation size for explicit matroids},pdfauthor={William Bergamo},
 pdfsubject={Astra Papers 022. Preprint. Partial Lean verification. No peer review.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}

\newcommand{\lp}{\log_2}
\newcommand{\cB}{\mathcal B}
\newcommand{\repo}{\href{https://github.com/bugduino/astra-papers/tree/main/papers/022-stable-matroids}{Study 022 repository}}
\allowdisplaybreaks[1]
\fancypagestyle{opening}{\fancyhead{}}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\Large\bfseries\color{ink} Stable weighted basis counting and exponential\\[3pt]
 formulation size for explicit matroids\par}
\medskip
{\large William Bergamo}\\[2pt]
Independent Researcher \quad $\cdot$ \quad 30 December 2026\\[2pt]
{\small Preprint v1 \quad $\cdot$ \quad Partial Lean verification \quad $\cdot$ \quad No peer review}
\end{center}
\begin{abstract}
We construct a single sequence of matroids with deterministic polynomial-time independence tests. For every fixed maximization factor below two and every fixed finite minimization factor, linear and semidefinite formulations for weighted bases have exponential size in the ground-set cardinality, even for zero-one objectives. Applying the bounded-independence theorem of Pelleriti and Pokutta to algebraic geometry codes removes the logarithmic losses in their efficient matroid construction. Yet a deterministic polynomial-time algorithm builds positive rational circuits that approximate the weighted basis sum at all positive weights. The circuits allow division and remain accurate under independent inverse-polynomial perturbations, with polynomial sensitivity at every gate. Within each block, keeping at most one constraint incurs exponentially small error relative to the surviving mass. For finer accuracy, enumeration is affordable.
\end{abstract}
\section{One family, two ways to process weights}
A matroid is a nonempty hereditary family of independent subsets in
which the smaller of two sets of unequal size can always grow by one
element of the larger. Its maximal independent sets, called bases,
therefore have the same size. Given a weight for each element, we can
maximize the sum of weights on a basis by the greedy algorithm. Can
one fixed small system of inequalities, perhaps in a much larger space,
serve all choices of weights? What if we also have an efficient way to
add up the products of weights over \emph{all} bases?

We give an example where even a robust circuit for this second task
coexists with an exponential obstruction to the first representation.
This answers the efficient full-exponent issue highlighted in
\cite[Remark D.10]{PP} for general matroids. The exponential rate is
measured per ground element. It can be extremely small, and the first
nontrivial instances are enormous.

\paragraph{The idea.}
Start with all $n$-subsets of a grid. For each of many special
$n$-sets, forbid subsets that agree with it too much. These special sets
are words of a code. Two properties pull in different directions.
A small sample of a random word looks completely uniform, which hides
the constraints from small formulations. Yet the words are far apart.
At any price vector, at most one forbidden region per block can attract
substantial mass. We can find it by decoding. Even when it consumes
almost everything, an estimate \emph{after conditioning} controls the
relative loss from all the others.

\paragraph{A small illustration.}
Take two disjoint groups of four, choose four elements, and allow at
most three from either group. Give each element of the first group
weight $t$ and each of the second weight one. Before the constraints the
sum is
\[
 t^4+16t^3+36t^2+16t+1,
\]
since choosing $i$ from the first group gives $\binom4i^2$ choices.
Impose just the first cap and call the remaining sum $W'$. The true sum
is $W'-1$. As $t$ grows, the fraction retained by the first cap tends
to zero, yet the relative loss from skipping the second cap is only
$1/W'$ measured against $W'$. Section~\ref{sec:count} proves a uniform
version for the large construction. This example only illustrates the
choice of denominator.

\subsection{Models and theorem}
Write $\cB$ for the bases on $N$ elements, $C$ for the convex hull of
their incidence vectors and $C[\lambda]=C+\lambda(C-C)$ with Minkowski
operations. A linear formulation has an affine space with $R$ linear
inequalities. A semidefinite formulation uses an affine space and a real
symmetric affine matrix of order $R$ constrained to be positive
semidefinite. Equations are free. Several matrix blocks count by total
order. A lift uses an affine image of this feasible region.

For optimization, fix a feasible representative of every solution
before seeing the instance. For each objective we allow an arbitrary
affine function giving the exact solution values on these points.
The supremum over the formulation must be at most $\alpha$ times the
true maximum, or the infimum at least the true minimum divided by
$\alpha$, respectively. This includes ordinary linear objectives on
a projected relaxation. There is no bound on coefficient precision.
Write $w(B)=\prod_{i\in B}w_i$ for the \emph{counting} convention and
$Z(w)=\sum_{B\in\cB}w(B)$.

\begin{theorem}\label{main}
There is one sequence of matroids, one for each $N\ge1$, with a
deterministic polynomial-time constructor and independence test.
It has the following properties.
\begin{enumerate}
\item For every fixed $0\le\lambda<1$, any lift with image between
$C$ and $C[\lambda]$ has $R=\exp(\Omega_\lambda(N))$ or larger.
\item Even for zero-one additive objectives, maximizing over bases
or independent sets with any fixed $1\le\alpha<2$, or minimizing over
bases with any fixed finite $\alpha\ge1$, requires
$R\ge\exp(\Omega_\alpha(N))$. For minimization with
$1\le\alpha_N\le K N^a$, fixed $K>0$ and $0\le a<2/3$, the bound is
$\exp(\Omega_{K,a}(N^{1-3a/2}))$.
\item At $\lambda=1$ or at maximization factor two for nonnegative
weights, linear size suffices. For any sequence approaching either
threshold from below, size $\exp(o(N))$ suffices for that task.
\item Given $N,p\ge1$ in unary, in deterministic polynomial time one
can construct a circuit with positive rational constants and binary
$+,\times,/$ gates. There is a polynomial $B=B(N,p)\ge1$ such that
for every $x\in\R^N$ and every vector of log faults
$\|\eta\|_\infty\le1/B$,
\[
 \left|\lp R_{\rm out}(2^x,\eta)-\lp Z(2^x)\right|\le 1/p,\qquad
 \|\nabla_{x,\eta}\lp R_g(2^x,\eta)\|_1\le B
 \quad\text{for every gate }g.
\]
Here $R_g$ denotes its actual positive value. A separate factor
$2^{\eta_i}$ may multiply each input use at a gate and each gate
output, including leaves. The same circuit works for all $x$.
\end{enumerate}
\end{theorem}

The lower bounds are asymptotic. In particular both the base and
independence polytopes need exponential exact lifts. A simplex on the
at most $2^N$ solutions gives an exponential upper bound. The counting
algorithm allows division and time polynomial in inverse accuracy.
We make no claim of exact evaluation of $Z$ or of a deterministic
approximation scheme for arbitrary matroids.

\subsection{Comparison and proof plan}
Rothvo\ss{} \cite{R} gave an exponential existence result by counting.
For the explicit problem see Aprile \cite{A} and Ferroni and
Schr\"oter \cite{FS}. Pelleriti and Pokutta \cite[Theorems D.1--D.2]{PP}
already obtained the optimization thresholds and the growing minimum
factor regime. For one efficient family their exponents have a divisor
$(\log N)^{5/2}(\log\log N)^3$. For a fixed cutoff below two their
efficient construction retains $(\log N)^{5/2}$, and their full
exponent construction drops the efficient oracle requirement. We
remove both losses with an efficient oracle. We use their cap
construction and their rank theorem directly. Their Remark D.5
already describes the direct test for short symbols. Our choice of
codes keeps the symbol size fixed at each cutoff while allowing a
linear range of uniform coordinates. A direct sum accommodates all
fixed cutoffs. The same codes have few enough words and enough
decoding margin for deterministic relative counting.

For general matroids, deterministic exponential-factor approximation
\cite{AV} and randomized arbitrarily accurate approximation \cite{AL}
have different guarantees. Subtraction-free computation with division
has a long history, including exact spanning-tree algorithms
\cite{FGK}. Our circuit statement concerns this particular explicit
family and includes all intermediate sensitivities. It precludes a
general conversion of these circuits to subexponential ordinary
formulations at the stated accuracies. It gives no separation of
general complexity classes.

Section~\ref{sec:code} builds and tests a block. Section~\ref{sec:lower}
proves the formulation bounds. Sections~\ref{sec:count}--\ref{sec:lift}
give the counting algorithm and implement it robustly. The appendix
supplies a common polynomial time bound for the code construction.

\section{A block of constraints that can be decoded}\label{sec:code}
Fix integers $j\ge3$ and $e\ge2$. Set
\[
 A=2^j,\quad \epsilon=A^{-1},\quad r=A^{12},\quad
 Q=r^2=2^b,\quad b=24j,\quad n=(r-1)r^e,\quad m=Qn.
\]
We use the following integers
\[
 h=8n/r,\quad t=h/2,\quad d=t/2,\quad
 \tau=n/2+\epsilon n,\quad T=\tau-\epsilon n/2,\quad L=\epsilon^2 n .
\]
Here $m$ is the number of ground elements. For later use,
\begin{equation}\label{small}
 b\le d,\quad h\le\epsilon n/4,\quad
 b(h+1)\le L/4096,\quad \lp(n+1)\le\sqrt n\le L/4096 .
\end{equation}
Indeed $n\ge A^{35}$, $h+1\le 9n/r$ and
$4096\cdot216j\le 2^{10j}$ for $j\ge3$ (the right side grows faster
at each step). We also have $\epsilon n/16\ge2$ and
$2^{-L/4096}\le\epsilon/16$.

\subsection{Two lists of words}
Over $k=\F_Q$ use the Garcia--Stichtenoth tower
\[
 x_{i+1}^r+x_{i+1}=\frac{x_i^r}{x_i^{r-1}+1},\qquad 1\le i<e .
\]
We use the standard tower facts and Riemann--Roch as stated in
\cite[Sections 4.1 and 4.4]{GX}. The genus is $g\le r^e$.
There is a unique totally ramified rational place $P$ over infinity
of $x_1$. Each value with $x_1^r+x_1\ne0$ splits completely,
giving $(Q-r)r^{e-1}=n$ chosen evaluation places. Order the tuples
of field values lexicographically in a fixed binary representation.
Let $V_s$ be evaluation at these places of the functions $L(sP)$
having only a possible pole at $P$ of order at most $s$.
Evaluation is injective for $0\le s<n$ by counting zeros.
Products of vectors from $V_s,V_u$ coordinate by coordinate lie
in $V_{s+u}$.

Take $\mathcal Z=V_h$ and $\mathcal Y=v+V_h$ with
$v\in V_{h+1}\setminus V_h$, choosing the first qualifying row in
a deterministic reduced basis. For any divisor of degree at least
$2g-1$ the dimension is its degree plus $1-g$. Thus $v$ exists.
Subtracting any $t$ of the evaluation places from $hP$ leaves
degree $h-t\ge2g-1$ and drops the dimension by exactly $t$.
The projection to those symbols is onto. In either list a uniform
word therefore has independent uniform symbols on any $t$ positions.
Writing each symbol bijectively as $b$ signs gives $t$-wise uniform
bits, since $t$ bits touch at most $t$ symbols. Distinct words of
$\mathcal Z$ agree in at most $h$ positions, and words from opposite
lists agree in at most $h+1$, by the same zero bound. Finally
$\lp|\mathcal Z|\le b(h+1)$.

\subsection{The matroid and a larger search region}
Use ground set $[n]\times k$. For any word $z$ let
$D_z=\{(i,z_i):1\le i\le n\}$. Call $D_z$ for $z\in\mathcal Z$
a center. Impose the caps
\begin{equation}\label{caps}
 |I|\le n,\qquad |I\cap D_z|\le\tau\quad(z\in\mathcal Z).
\end{equation}
These are the elementary split constraints of \cite{split,PP}.
Indeed any two centers meet in at most $h$, so their overlaps with
$I$ sum to at most $n+h<2T<2\tau$. There is at most one tight cap.
Given a larger feasible $J$, in the tight case $J$ has more elements
outside that center than $I$ does. Add a new one from there.
Otherwise any new element works. Heredity is immediate, and every
$D_y$ for $y\in\mathcal Y$ is a basis of size $n$.
This block is nonbinary. Contract $n-2$ elements of one such basis
and restrict to any four remaining elements. Every pair completes a
basis because $h+3\le\tau$. The resulting uniform rank-two matroid
on four elements cannot be represented over $\F_2$, which has only
three nonzero vectors in dimension two. This distinguishes the
construction from the binary family in \cite{binary}.

\begin{lemma}\label{decode}
For any $I$ of size at most $n$ one can find the center with overlap
at least $T$, or certify there is none, deterministically in time
polynomial in $m$ with an absolute exponent.
\end{lemma}
\begin{proof}
Erase positions having zero or several elements of $I$, leaving
singleton symbols $y_i$. Write $\ell$ for the number erased. If a
target word exists and $u$ singletons are wrong, then
\[
 2u+\ell\le 2(n-|I\cap D_z|)\le n-\epsilon n .
\]
In fact the number of multiple positions cannot exceed the number
of empty ones. Report no candidate if $U=\lfloor(n-\epsilon n-\ell)/2\rfloor<0$.
Put $s=U+2r^e$. Then $2U+\ell+2r^e+h<n$ since
$2/(r-1)+8/r<\epsilon$.

Solve for $E\in V_s$, $F\in V_{s+h}$ with $F_i=E_i y_i$ on
singletons and $E\ne0$, checking a basis of the linear solution space.
If the target exists, $\dim V_s>U$ provides a nonzero locator $E$
vanishing on the errors, and $F=Ez$ works. Conversely in this case
every solution satisfies $F=Ez$, since the difference in $V_{s+h}$
vanishes at $n-\ell-U>s+h$ or more positions. At more than $h$
positions $E_i\ne0$, so $F_i/E_i$ there determines at most one word
of $V_h$. Recover by linear equations. Report no candidate on any failure and
always retest the overlap. This also handles inputs without a target.
The appendix constructs all the needed matrices uniformly.
\end{proof}
An actual violation has overlap above $T$. Thus the lemma gives an
independence oracle. The extra margin will be important for counting.

\section{Why formulations must be large}\label{sec:lower}
\subsection{The rank calculation}
For a nonnegative matrix let $\mathrm{rank}_+$ and
$\mathrm{rank}_{\rm psd}$ be the least vector length and the least
matrix order in factorizations by inner products of nonnegative
vectors and trace products of real positive semidefinite matrices,
respectively. We use the following result of Pelleriti and Pokutta
\cite[Theorem 3.1]{PP}. Suppose two encodings $\phi,\psi$ are each
$2d$-wise uniform signs under uniform sampling from their respective
index sets. Suppose $M_{zy}=F_y(\phi(z))\in[0,1]$ for polynomials of
degree at most $d$. Let $T_u$ average the polynomial under independent
bit noise, keeping each sign equal to its initial value with probability
$(1+u)/2$. If $\E_y (T_{\rho^2}F_y)(\psi(y))\le-\delta$ with
$0<\rho<1$ and $\delta>0$, then for absolute $c_1,c_2>0$,
\begin{equation}\label{pp}
 \delta\exp(c_1 d(1-\rho)^{3/2})
 \le c_2\min\{\mathrm{rank}_+M,(\mathrm{rank}_{\rm psd}M)^2\}.
\end{equation}

Take the two sign encodings above. For $\tau/n\le c<1$ consider
\[
 M_{zy}=c-|D_z\cap D_y|/n,\qquad z\in\mathcal Z,\quad y\in\mathcal Y .
\]
The entries lie in $[0,1]$. Each symbol agreement indicator is a
product of $b$ affine bit tests $(1+\sigma_i u_i)/2$, where
$\sigma_i$ is the desired sign and $u_i$ the variable sign. Thus the
display defines $F_y$ of degree at most $b\le d$. With
$\gamma=1-c$ and $\rho=1-\gamma/(2b)$, at the column's own word
\[
 (T_{\rho^2}F_y)(\psi(y))
 = c-\left(\frac{1+\rho^2}{2}\right)^b
 \le c-\big(1-b(1-\rho)\big)=-\gamma/2 .
\]
Here $(1+\rho^2)/2\ge\rho$ and we used Bernoulli's inequality.
Both lists have the required $2d$ uniformity. This is precisely where
a fixed alphabet helps. The degree cost per agreement is constant
for fixed $j$, and $d=2m/(rQ)$ is linear in $m$.

\subsection{From a formulation to a factorization}
For clarity, let a formulation of size $R$ be given. Evaluate
nonnegative affine functions on its feasible points, one row per
function and one column per chosen point. The resulting matrix has
the corresponding factorization size at most $R+1$. Here is an
argument that also covers singular feasible pencils.

Restrict to the affine hull of the nonempty feasible set. In the
semidefinite case take a feasible matrix of maximal rank. Its kernel
is common to all feasible matrices, since the kernel of their
midpoint is the intersection. The kernel equations hold on the
affine hull, so compression to its orthogonal complement preserves
feasibility and leaves a positive definite value at some point $u_0$.
For linear inequalities just delete coordinates identically zero
and average finitely many feasible points to make the rest positive.
Write $H(u)$ for the resulting pencil or vector. The cone
\[
 \{a+\langle D,H(\cdot)\rangle: a\ge0,\ D\succeq0\}
\]
(with nonnegative entries in the vector case) is closed. Convergence
at $u_0$ bounds $a$ and the trace or entry sum, hence permits a
convergent subsequence of certificates. This includes the empty
pencil. If some valid affine function lay outside, separation would
give a functional nonnegative on the cone and negative on the function.
Perturb it by a small positive multiple of evaluation at $u_0$ and
normalize on the constant one. Such a functional on affine functions
is evaluation at a point of the affine hull. By self-duality that
point is feasible, a contradiction. Append a scalar coordinate for
$a$ and one for the constant in its opposite factor, giving the claim.

For a lift of the block take the upper slack on center overlap divided
by $n$. On $C[\lambda]$ the upper bound is $(1+\lambda)\tau$
because overlaps are nonnegative on $C$. For maximization take
the center indicator as objective, and for minimization take the
indicator of the complement. Every basis has at least $n-\tau$
elements in the complement. The valid slacks at the representatives
of $D_y$, in order, are the displayed matrix with
\begin{equation}\label{cs}
 c=(1+\lambda)\tau/n,\qquad
 c=\alpha\tau/n,\qquad
 c=1-(n-\tau)/(n\alpha).
\end{equation}
Indeed the last slack is the cost minus $(n-\tau)/\alpha$, divided by
$n$. The same maximum proof applies to independent sets.
Combining with \eqref{pp}, whenever $c<1$ we have
\begin{equation}\label{finalrank}
 (R+1)^2\ge \frac{\gamma}{2c_2}
 \exp\left(c_1\frac{2m}{rQ}
                    \left(\frac{\gamma}{2b}\right)^{3/2}\right).
\end{equation}

\subsection{One sequence and the endpoint}
For each $j\ge3$ allocate $\lfloor N/2^j\rfloor$ elements. Use the
largest block of that type fitting this quota, skipping it if level
two does not fit. Take the direct sum, filling unused elements with
loops (elements in no independent set). An independent set contains no loop and is independent in every block. Bases are products of
block bases. The quotas fit by geometric summation. Only
$j\le\lp N$ need be tried, and successive sizes grow by $r$. Test
sizes by integer arithmetic before building any field.
For each fixed $j$ the block eventually has
$m>\lfloor N/2^j\rfloor/r=\Omega_j(N)$.

For fixed $\lambda<1$ or $\alpha<2$ choose $j$ sufficiently large
that the corresponding first or second $c$ of \eqref{cs} is below
one. Project to this block for the lift, or use zero objectives
elsewhere and fix arbitrary other solution components. For the
minimum use $j=3$, giving $\gamma=3/(8\alpha)$. For
$\alpha\le KN^a$ the exponent in \eqref{finalrank} is at least a
positive constant times $N^{1-3a/2}$. The logarithm of the prefactor
costs only $O_{K,a}(\log N)$, which is absorbed for $a<2/3$.
This proves the first two parts of Theorem~\ref{main}.

The fixed-factor minimum result also holds for two positive
integer costs depending only on $\alpha$. Let $r_*$ be the full rank.
Charge one everywhere plus an integer $H_*$ on the complement of the
center within the $j=3$ block. The optimum is at least
$r_*+H_*(n-\tau)$. Subtract this lower bound divided by $\alpha$
from the cost and divide by $H_*n$. This adds
$(1-1/\alpha)r_*/(H_*n)$ to the last $c$ of \eqref{cs}. Since $r_*/n$
is eventually bounded by a fixed constant, choosing $H_*$ sufficiently
large keeps $1-c\ge 3/(16\alpha)$. Equation~\eqref{finalrank} applies.

For the converse, the block base polytope is exactly the box
$[0,1]^m$ with coordinate sum $n$ and the center caps.
Indeed at most one cap can be tight, by the same overlap inequality
for fractional vectors. At a fractional vertex two fractional
coordinates could be varied oppositely, choosing them on the same
side of any tight cap. Such a pair exists by integrality of the
total and of both group sums in the tight case. This contradicts
extremality. The independent set description replaces equality by
$\le n$, by the same argument (when the total is slack, vary one
fractional coordinate outside a tight cap, or two within it).

Drop all caps and call the resulting base relaxation $H$. Then
\[
 C\subseteq H\subseteq C[\lambda_j],\qquad
 \lambda_j=(n-\tau)/\tau.
\]
It suffices to check incidence vectors $X$ of $n$-sets by the same
vertex argument. At most one cap can fail. For a failed center choose
a basis $Y$ missing it entirely. Start from any translate basis and
replace its at most $h+1$ elements in that center by fresh elements
outside both sets. Every cap sees at most $2(h+1)\le\tau$ afterwards.
Then $(X+\lambda_j Y)/(1+\lambda_j)$ satisfies every cap, including
the failed one. Rearrangement proves the inclusion. On the independent
set relaxation without caps, multiplying by $\tau/n$ enforces every
cap. Thus for either maximum with nonnegative weights, dropping the
caps costs factor at most $1+\lambda_j=n/\tau$.

These statements combine over blocks, with loops fixed at zero.
At the endpoints all caps can be dropped, using at most $2N$ box
inequalities and at most one size inequality per block. For a
sequence approaching an endpoint, keep caps only on blocks where
the displayed guarantee is insufficient. Every fixed finite set
of indices eventually needs no caps. Hence the largest block still
needing them has size $o(N)$ by its quota (use zero for an empty
collection). Even listing all its caps and those of the other
retained blocks costs at most $N\,2^{o(N)}$. This proves part three
and explains why a uniform exponential rate up to the threshold
would be false.

\section{Keeping at most one cap per block}\label{sec:count}
In one block assign arbitrary positive element weights. On all
$n$-sets $I$ use probability proportional to $w(I)$. Write $k_D(I)$
for $|I\cap D|$. Select a center if $\E k_D\ge T$. There can be at
most one, since for distinct centers $D,D'$,
\begin{equation}\label{both}
 k_D+k_{D'}\le n+h<2T .
\end{equation}

\begin{lemma}\label{single}
Let $W$ be the sum over block bases. Let $W'$ be the sum over all
$n$-sets enforcing only the selected cap if there is one. Then
\[
 (1-2^{-L/256})W'\le W\le W'.
\]
For rational weights the selection and $W'$ can be computed exactly
in deterministic polynomial time in $m$ and the weight bit length.
\end{lemma}
\begin{proof}
For any center $D$, the masses of $k_D=i$ before normalization are
\[
 w_i=E_i(D)E_{n-i}(D^c),\qquad 0\le i\le n,
\]
where $E_i(S)$ is the degree-$i$ elementary symmetric sum over $S$.
They are all positive since $m\ge2n$. We use
$E_{i-1}(S)E_{i+1}(S)\le iE_i(S)^2/(i+1)$ for $1\le i<|S|$.
Fix the intersection and union of the ordered pair in the products.
If the intersection has size $i-s$, identical monomials have
multiplicities $\binom{2s}{s-1}$ and $\binom{2s}{s}$, with ratio
$s/(s+1)\le i/(i+1)$, including zero for $s=0$.
Consequently
\[
 w_{i-1}w_{i+1}/w_i^2\le\exp(-1/(n+1)) .
\]
This holds also on truncation to an initial interval. From a mode
$m_0$ each first outward ratio is at most one and subsequent ratios
decrease by at least the displayed exponential factor. At distance
$s$ the weight is thus at most
$w_{m_0}\exp(-s(s-1)/(2(n+1)))$. On truncation to $i\le\tau$ use
mode $\min(m_0,\tau)$.

For $s\ge2$ the exponent in absolute value is at least $s^2/(8n)$.
Divide by at least the modal mass and sum over at most $n+1$
possibilities. By \eqref{small} the resulting tails, about the
appropriate mode in either law, are bounded by
\begin{align*}
 \Pr(|i-m_0|\ge\epsilon n/16)&\le(n+1)e^{-L/2048}
                                  \le2^{-L/4096},\\
 \Pr(|i-m_0|\ge\epsilon n/4)&\le(n+1)e^{-L/128}
                                  \le 2^{-L/128+L/4096}.
\end{align*}
The first estimate bounds the distance of the original mean from
its mode by $\epsilon n/16+n2^{-L/4096}\le\epsilon n/8$.

If there is no selection, each mode is at most
$\tau-3\epsilon n/8$. The second tail bounds each violation. Summing
over at most $2^{L/4096}$ centers gives the result.
If $D$ is selected, its mode is at least $\tau-5\epsilon n/8$, even
after truncation. Condition on $k_D\le\tau$. A violation at any
different center forces
\[
 k_D<n+h-\tau\le\tau-7\epsilon n/4
\]
by \eqref{both}. Under this conditioning the second tail bounds
\emph{all} remaining violations at once. The normalizing mass is
now $W'$, however small its ratio to the original sum.

To find the selection compute the inclusion probabilities
$\pi_i=w_i^{\rm elt} E_{n-1}([m]\setminus\{i\})/E_n([m])$, using
$w_i^{\rm elt}$ for the weight of element $i$. They lie in $[0,1]$
and sum to $n$. Lay out successive half-open intervals of these
lengths on $[0,n)$. A uniform $u\in[0,1)$ selects the intervals
containing $u,u+1,\ldots,u+n-1$. There are exactly $n$ distinct
intervals selected and each has inclusion probability its length.
The fractional parts of endpoints cut $[0,1)$ into at most $m+1$
pieces of constancy. Use their rational midpoints. This distribution
reproduces the needed means. A selected center must have overlap at
least $T$ on some representative. Apply Lemma~\ref{decode} to each
and check proposed centers against $\sum_{i\in D}\pi_i\ge T$.

Finally compute $W'$ by summing $w_i$ through $\tau$ for that
center, or using the unrestricted sum. Elementary symmetric sums
are coefficients of $\prod_i(1+w_i^{\rm elt} X)$ and need only
successive polynomial multiplication through degree $n$. Clearing
each element denominator once gives integer coefficients of bit
length bounded by the sum of input bit lengths plus $O(m)$.
The probabilities and interval sums likewise have polynomial length.
\end{proof}

\subsection{From one block to prescribed accuracy}
Given positive rational weights on the full sequence, if
$Np\le 2^{L/1024}$ use the estimate $W'$ for this block. Its error
in base-two log is at most $4\cdot 2^{-L/256}\le1/(2048Np)$,
using $L/256\ge13+L/1024$. In the other case enumerate
$|\mathcal Z|\le2^{L/4096}<(Np)^{1/4}$ centers by the generator
matrix. Subtract the sum of the upper tails beyond $\tau$ from the
unrestricted sum exactly. No two violations coincide by \eqref{both}.
These are integer calculations after denominator clearing and the
answer is positive. No subtraction operation on positive circuit
inputs is required. Multiplying the block estimates, ignoring loops,
adds log errors to at most $1/(2048p)$. The time is polynomial in
$N+p$ and the rational input length.

\section{All real prices in one circuit}\label{sec:real}
We first construct a network in log coordinates with binary
$+,-,\min,\max$ and rational constants. Section~\ref{sec:lift}
implements it by positive rational operations. Write
$x(B)=\sum_{i\in B}x_i$.

\subsection{Removing very large price gaps}
Sort $x$ into $s_1\ge\cdots\ge s_N$, write $S_i$ for the prefix set
with consistent tie breaking and $r_i$ for its matroid rank.
Greedy takes an element exactly when feasible. It makes a maximal
independent set in every prefix and therefore a basis $G$ attaining
all $r_i$ simultaneously. For $i<N$ put
\[
 d_i=s_i-s_{i+1},\quad H=N+16p+32,\quad t_i=\min(d_i,H),\quad
 D_{ij}(u)=\min(u,\max(0,x_j-s_{i+1})).
\]
For $u=d_i$ or $t_i$, this is $u$ times prefix membership, even
at a zero gap. Define
\[
 x'_j=\sum_{i<N}D_{ij}(t_i)\in[0,NH],\qquad
 C_0=r_Ns_N+\sum_{i<N}(d_i-t_i)r_i .
\]
For each basis $B$, the identity
$x(B)=r_Ns_N+\sum_{i<N}d_i |B\cap S_i|$ gives
$x(B)\le C_0+x'(B)$, with equality on $G$. A strict inequality
requires a prefix with $d_i>H$ and a rank deficit at least one.
Thus $x'(B)\le x'(G)-H$ in every changed term. Dividing the sum of
these increases by at least the original greedy term gives
\[
 0\le C_0+\lp Z(2^{x'})-\lp Z(2^x)\le 2^{N+1-H}
\]
by $\lp(1+z)\le 2z$ for $z\ge0$.

Sorting can use a fixed insertion network. At each gap size $u$
give the pair $D_{ij}(u),u-D_{ij}(u)$ to a Boolean circuit computing
the unary rank by a greedy scan with the independence test. A bit
and its complement have amplitude $u$. AND takes minimum on the
first components and maximum on the second, OR reverses these,
and NOT swaps. Constants use $0,u$. Summing the first components
of the unary outputs gives $ur_i$ also at $u=0$, when every signal
vanishes. Subtract the two such sums for the correction. The total
rank $r_N$ is known. Thus this network never has to multiply an
unbounded real by an approximate bit.

\subsection{A finite calculation with a margin}
Let $\beta$ be the largest power of two at most $1/(2048Np)$ and
$J=4N+1$. For each shift $j=0,\ldots,J-1$ and each $x'_i$, test
against thresholds
\[
 q=\beta(l+j/J),\qquad 0\le l<NH/\beta,\quad l\ \text{integer}.
\]
The number passed times $\beta$ gives a grid value $z_i\in[0,NH]$
within $\beta$ of $x'_i$. At most one shift per coordinate has a
threshold at distance less than $\beta/(4J)$ because the pooled
spacing is $\beta/J$. Use
\[
 \max(0,\min(1,1/2+(4J/\beta)(x'_i-q)))
\]
and its complement. Integer multiplication here is repeated addition.
For at least $J-N$ shifts all tests give the intended bits.

At each shift use unit-amplitude Boolean pairs to count the passed
tests and implement the following deterministic bit algorithm.
Polynomial time gives polynomial circuits by unrolling the tape
updates with polynomially many slots and steps.
\begin{enumerate}
\item Approximate $2^{z_i}$ by positive rationals of relative error
at most $1/(8192Np)$. Each basis log weight changes by at most
$1/(2048p)$, hence so does the log sum by termwise comparison.
\item Use Section~\ref{sec:count}, then approximate the log of the
resulting rational to $1/(2048p)$. Round to a mesh $\xi$ equal to a
power of two in $[1/(4096p),1/(2048p)]$ and clip to $[0,N^2H+N]$,
which contains the true grid log sum.
\end{enumerate}
For the bit bounds, split the exponent into integer and fractional
parts and use binary shifting and the Taylor series for the exponential
on the bounded part times $\ln 2$. For logarithms normalize to
$1\le y\le2$ and use
$\ln y=2\sum_{i\ge0}((y-1)/(y+1))^{2i+1}/(2i+1)$, also for $\ln2$.
The ratio inside the power is at most $1/3$. The exponential tail
on $[0,1]$ is bounded by twice the first omitted term after degree
one. Rational interval bounds with these tails give the requested
accuracies in polynomially many bits and operations, since
$\ln2>1/2$ and the integer exponent is polynomially bounded.
Use the same method for signed log constants by reciprocation.

Return the rounded value in unary units of $\xi$, replacing each
output bit $u$ by $\min(u,\xi)$ and summing. The length is polynomial.
For Boolean strings outside the specified format give bounded defaults.
For the exceptional shifts no Boolean interpretation is needed.
Each good shift has error at most $1/(64p)+N\beta$ in log relative
to the clipped input, the last term by comparing basis scores.
Take the median by comparisons and add $C_0$. Including clipping,
the resulting ideal real network has error below $1/(16p)$.

\section{A stable positive implementation}\label{sec:lift}
A near tie at a comparison is harmless for the value. Repeated
derivative growth at ties could still be exponential. We give the
details that keep this growth polynomial.

\subsection{Layer accounting}
Let $s\ge100$ be a polynomial integer bound on $p$, the gate count
of the real network and the number of leaves of every sum tree,
including repeated leaves. Expand each integer multiple literally.
Between unrestricted networks of comparisons, the number of successive
layers of sum or difference trees can be bounded by 16. To see the
bound, after sorting form the gaps and offsets, then complementary
prefix signals. After rank comparisons, sum the unary ranks and
clipped contributions, difference the two rank sums and sum for
$C_0$, including an independent tree for $r_Ns_N$. On the grid path
subtract thresholds, sum the multiples, add the half and after
clipping form the complements. The Boolean networks use comparisons
and wire swaps only. Sum the clipped unary outputs and after median
selection add $C_0$. These steps fit within 16 tree layers and 17
comparison layers even with empty layers for alignment.

Give every real gate, including readings, an additive value error
at most $\Delta$, a dyadic number in $[s^{-82},s^{-80}]$.
A comparison layer increases the largest discrepancy by at most
$s\Delta$ by nonexpansion in maximum norm. A tree layer takes an
incoming bound $D$ to at most $sD+2s\Delta$. For scalar differentials
suppose a comparison row has absolute row sum at most $1+1/s$
and each gate adds a source of magnitude at most one. A comparison
layer takes an incoming bound $D$ to at most $3D+3s$ by
$(1+1/s)^s<3$, and a tree layer to $sD+2s$. These bounds include
intermediate nodes. Thus $s^{60}\Delta$ bounds all value errors
and $s^{60}$ all such differentials starting with unit readings.
For instance each of the 33 layers multiplies the preceding bound
plus one by at most $4s$ in normalized units. Since
$(4s)^{33}\cdot 2\le s^{60}$, the extra value error is below $1/(16p)$.

\newpage
\subsection{Comparisons with nearly nonexpanding log derivatives}
Use multiplication and division for real addition and subtraction.
Supply positive rationals for exponentiated constants within
$\Delta/4$ in log. For a maximum with positive incoming values
$X=2^x,Y=2^y$, take $k=256s$ and implement
\begin{equation}\label{avg}
 \frac1k\sum_{j=1}^k
 \frac{X^{M+1}+(q_jY)^{M+1}}{X^M+(q_jY)^M},
 \qquad q_j=1+\frac{j\Delta}{16k}.
\end{equation}
Use reciprocals of inputs and output for a minimum. Choose by
doubling a power of two $M\ge k$ satisfying
\[
 M\Delta/(128k)\ge4(s^2+\lp M+10).
\]
This takes polynomial size even for products of $M$ copies, since
the left side grows linearly in $M$ and $1/\Delta\le s^{82}$
(for example a power between $s^{100}$ and $2s^{100}$ suffices).
Implement each power with a tree on separate uses.

Each shift in log is at most $\Delta/8$. At shifted gap of absolute
size $u$ the deficit of the exact log ratio below the shifted maximum is
\[
 \lp(1+2^{-Mu})-\lp(1+2^{-(M+1)u})\le u2^{-Mu}\le 1/M .
\]
The first inequality follows by integration in the exponent.
Allow independent primitive log faults of magnitude at most
$M^{-6}$. Holding the incoming values fixed, each of the four
powered terms in a ratio then acquires a log offset of magnitude
at most $20M^{-5}$, including adjacent sum and quotient errors.
Indeed a shifted input copy needs a constant reading, two uses
and a product output, with at most five further errors for an
input reciprocal. A power tree adds at most three errors per
internal product. The output path through a sum and division adds
at most six, which can be absorbed into the terms by distributing
common factors. The averaging tree similarly perturbs the coefficient
$1/k$ of each summand by at most $10(k+1)M^{-6}$ in log, counting
the final scaling and possible reciprocal. These offsets depend
only on faults. A positive sum changes in log by at most the largest
summand log change. Thus the comparison error is below $\Delta$,
as are ordinary gate and reading errors.

For the derivative row put $t=x-y-\lp q_j$ and
$\sigma(v)=1/(1+2^{-v})$. With the four offsets $a,b,c,d$ held fixed
the first entry for a log ratio is
\[
 D_j=(M+1)\sigma((M+1)t+a-b)-M\sigma(Mt+c-d).
\]
The second is $1-D_j$ by homogeneity. Without offsets $|D_j|\le2$,
since the difference of the two logistic values times $M$ is bounded
in magnitude by $M|t|(\ln2)2^{-M|t|}$. The offsets change $D_j$ by
at most $100M^{-4}$ by the derivative bound on $\sigma$. Thus the
row norm is at most seven. For $|t|\ge\Delta/(128k)$ the row has
distance at most $2^{-s^2}$ in absolute row sum from a selector.
Indeed each logistic tail is at most $2^{1-M|t|}$, and the sum of
the two entry errors is bounded by $2(2M+1)2^{1-M|t|}$.

Consecutive log shifts differ by at least $\Delta/(32k)$ by the
mean value theorem. At most one row can be exceptional. The log of
the average has derivative a convex combination of the rows, with
each coefficient at most $4/k$ because the shifted terms including
coefficient errors are all within $\Delta$ in log of the common
unshifted maximum minus $\lp k$. Hence its norm is at most
$1+2^{-s^2}+24/k\le1+1/s$. The two reciprocal signs for a minimum
preserve this estimate.

Finally take any direction of maximum norm at most one in all
prices and faults jointly. Holding incoming values fixed, the
local derivative sources inside \eqref{avg} are polynomial in $M+k$.
In log coordinates positive addition takes convex combinations,
products and quotients add or subtract, and each reading or use
adds at most one. Counting the expanded power trees as above gives
a bound $100(M+k+1)$ on a whole gadget's local source, including
reciprocals. Apply the layer estimate after scaling by this bound.
Substitution of the resulting incoming differential bounds into
each expanded tree also bounds every internal differential by a
polynomial. Taking the supremum over directions gives the joint
gradient norm. For instance $B=(s+M)^{100}$ dominates these bounds and $M^6$. The value errors above sum to less than $1/p$, proving
part four of Theorem~\ref{main}.

\appendix
\section{Uniform construction of the evaluation spaces}\label{app}
Explicit algorithms for this tower are established in
\cite{Shum,GX}. Our direct argument supplies a polynomial bound in $m=Qn$ with one absolute exponent for all field sizes and tower levels.

Write $K=k(x_1,\ldots,x_e)$, $x=x_1$, $D=x^r+x$, and $D_0$ for the
finite zero divisor of $D$. Put
\[
 l=r^{e-1},\qquad C_1=erl,\qquad B_0=2C_1rl.
\]
The extension $K/k(x)$ has degree $l$. The equations give the upper
bound and the $l$ places over one good value force equality. Every
step therefore has degree $r$. At $P$ the pole orders of $x_i$ are
$r^{e-i}$, since the right side defining $x_{i+1}^r+x_{i+1}$ has
the same pole order as $x_i$. Thus $\deg D_0=rl$.
The monomials
\[
 M_\nu=\prod_{i=2}^e x_i^{\nu_i},\quad 0\le\nu_i<r,\qquad
 b_\nu=\sum_{i=2}^e\nu_i r^{e-i}
\]
form a basis over $k(x)$, with pole orders $0,\ldots,l-1$ in some
order. Away from $D_0$ and $P$, all $x_i$ are regular with
$x_i^r+x_i$ nonzero modulo the place. This follows inductively by
writing the right side as $x_i^{r+1}/(x_i^r+x_i)$.
At any place the pole order of $x_i$ is at most its total pole degree
$[K:k(x_i)]\le l$, since one can adjoin variables in both directions
and the backward equations also have degree at most $r$. Consequently
$D^{C_1}M_\nu$ is regular at every finite place.

\paragraph{An ambient space.}
For $s\ge0$ let $W_s$ have $k$-basis
\[
 \frac{x^z M_\nu}{D^{C_1}},\qquad
 0\le z\le rC_1+\left\lfloor\frac{s-b_\nu}{l}\right\rfloor .
\]
Poles are bounded by $sP+2C_1D_0$. We claim $L(sP)\subseteq W_s$.
For one step $X^r+X=A_0$ the trace-dual basis to
$1,X,\ldots,X^{r-1}$ is
$1+X^{r-1}, X^{r-2},\ldots,X,1$. Indeed the conjugates are $X+\beta$
for $\beta\in\F_r$. Summing their powers gives zero through degree
$r-2$ and one at $r-1$, by summing powers in the multiplicative
group. The equation gives zero from $r$ through $2r-3$ and one at
$2r-2$. In characteristic two this gives exactly the stated dual.
By taking traces down one step at a time the products of the dual
elements form a dual family $M_\nu^*$. Their expansions also make
$D^{C_1}M_\nu^*$ regular at all finite places.

For $f\in L(sP)$ the coefficients of $D^{C_1}f$ in the monomial
basis are the traces of $D^{C_1}M_\nu^* f$ to $k(x)$. They are
polynomials, since elements regular above the finite line are
integral over $k[x]$ and their traces belong to this integrally
closed ring. Nonzero summands have pole orders distinct modulo $l$,
so there is no cancellation of the largest order at $P$.
Its upper bound $s+C_1rl$ gives the asserted bounds on $z$.

\paragraph{Removing finite poles.}
Take the least power $q$ of $Q$ greater than $B_0$. For $f\in W_s$,
\[
 f\in L(sP)\quad\Longleftrightarrow\quad
 f^q=g_0\quad\text{for some }g_0\in W_{qs}.
\]
The forward implication follows from the inclusion just proved.
A finite pole of $f$ would yield one of order at least $q$, exceeding
the total allowance $B_0$ for $g_0$. The condition at infinity is
already imposed.

This equation is linear over $k$ in both coefficient lists.
It suffices to impose it in power series through degree $H_0-1$ at
one good rational place $P_1$, where $H_0=1+q(s+B_0)$. Indeed the
difference has pole divisor bounded by $qsP+2C_1qD_0$, so vanishing
to order $H_0$ forces equality. Use the local parameter
$x-x(P_1)$, valid by unramified splitting. All denominators in the
recursion have nonzero constant term. At positive degree $v$ the
left side of the tower equation gives the new coefficient plus, if
$r$ divides $v$, the $r$th power of the already computed coefficient
at $v/r$. This computes all series recursively.

Solve the resulting system, project a solution basis to the first
coefficient list and evaluate it at all good tuples. Row reduction
gives the desired generator matrix. A field model can be found by
trying binary monic polynomials of degree $b$ and testing divisors
of positive degree at most $b/2$, in time polynomial in $Q$. Enumerate good
tuples by successive field trials. Each prefix extends and the
total number of prefixes is at most $en$. Since $s<n$ in the
applications, $q\le QB_0$, $l\le n$, $e\le n$ and $r\le Q$, the
numbers of coefficients, lengths of all series and operation counts
are bounded by fixed polynomials in $m=Qn$. This proves the claimed
uniformity, without any requirement that the block parameters
remain fixed during construction.

\section*{Proof status and contributions}
William Bergamo directed the research, designed and refined the prompts,
redirected the investigation and requested verification. OpenAI Astra
developed the mathematics, drafted most of the text and wrote the
verification code under his direction. A separate AI review challenged
the argument. No human proof check is reported. This preprint has
not been peer reviewed.

The \repo{} contains the source, small computational checks and a
statement-by-statement guide. Lean checks the abstract cap exchange
argument, several implications for tails, selection and conditional
loss, and a finite clipping inequality. The tower, decoding, rank and
formulation arguments, algorithmic bounds and circuit construction
are written proofs. Lean does not establish Theorem~\ref{main}.

\clearpage
\raggedright

\end{document}